\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Shortest-Path Algorithms: Triangle Inequality Optimality, Bellman--Ford Negative-Cycle Detection, and Dijkstra's Algorithm in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 25, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{ShortestPaths.lean}, namespace \texttt{ShortestPaths}) unifying the specification, invariant theory, and correctness proofs of classical single-source shortest-path algorithms on directed graphs with integer edge weights. Working over extended integer distances $\mathsf{Dist} := \mathsf{Option}\,\mathsf{Int}$ modeling $\mathbb{Z} \cup \{+\infty\}$ with a verified total order, absorbing addition, and minimum operation, we machine-check: (i) uniqueness of exact shortest-path distances and characterization of $+\infty$ as unreachability; (ii) the relaxation upper-bound invariant (walk-witnessability of all finite entries) and the triangle-inequality optimality criterion; (iii) a self-contained pigeonhole cycle-removal lemma bounding walk lengths by $n - 1$ in the absence of reachable negative cycles; (iv) the Bellman--Ford algorithm, proving the upper-bound invariant after every pass, the $k$-edge walk-length bound, exact shortest-path correctness without reachable negative cycles, and exact negative-cycle detection in both edge-relaxability (with an executable Boolean detector) and relaxation-pass improvement forms; and (v) Dijkstra's algorithm for non-negative edge weights, establishing its four-part settled-set invariant, termination in $n$ steps, and exact shortest-path correctness. All 24 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with \texttt{shortest\_eq\_none\_iff} using no axioms at all).
\end{abstract}


\section{Introduction}
Single-source shortest-path algorithms are among the most fundamental procedures in graph algorithms and combinatorial optimization \cite{bellman1958,ford1956,moore1959,dijkstra1959,clrs2022}. Their correctness rests on a tight interplay between three principles: (1) a \emph{relaxation invariant} ensuring every finite tentative distance is witnessed by a genuine directed walk from the source; (2) the \emph{triangle-inequality optimality criterion}, which characterizes exact shortest-path distances among witnessed assignments; and (3) structural arguments ruling out or exploiting cycles---either via pigeonhole cycle removal in Bellman--Ford or via a greedy settled-set cut invariant in Dijkstra's algorithm when edge weights are non-negative.

This manuscript accompanies a single-file, zero-dependency Lean~4.37.1 formalization (\texttt{ShortestPaths.lean}, namespace \texttt{ShortestPaths}) containing zero external imports, zero Mathlib dependencies, zero \texttt{sorry}s, zero custom axioms, and zero \texttt{native\_decide} calls. Every headline theorem is audited directly by the Lean~4.37.1 kernel \cite{moura2021}; the verbatim compiler output and \texttt{\#print axioms} audit are archived in \texttt{anc/verification.log}.

\section{Extended Distances, Weighted Graphs, and Shortest Paths}

\begin{definition}[Extended Integer Distances]
Define $\mathsf{Dist} := \mathsf{Option}\,\mathsf{Int}$, representing $\mathbb{Z} \cup \{+\infty\}$ with \texttt{none} denoting $+\infty$ and \texttt{some}~$a$ denoting $a \in \mathbb{Z}$. Equip $\mathsf{Dist}$ with:
\begin{itemize}
\item the order relation $\preceq$ (\texttt{dle}) where $x \preceq +\infty$ for all $x$, $+\infty \not\preceq a$ for all $a \in \mathbb{Z}$, and $a \preceq b \iff a \le b$ on $\mathbb{Z}$, along with its strict counterpart $\prec$ (\texttt{dlt}) and decidable Boolean mirrors \texttt{dleb} and \texttt{dltb};
\item absorbing addition $\oplus$ (\texttt{dadd}) satisfying $a \oplus b = a + b$ for finite operands and $x \oplus +\infty = +\infty \oplus x = +\infty$;
\item minimum $\min(x, y)$ (\texttt{dmin}), defined via \texttt{dleb}.
\end{itemize}
\end{definition}

The formalization establishes that $\preceq$ is a total order (\texttt{dle\_refl}, \texttt{dle\_trans}, \texttt{dle\_antisymm}, \texttt{dle\_total}), that $\prec$ agrees with the negation of reversed $\preceq$ (\texttt{dlt\_iff\_not\_dle}, \texttt{dle\_iff\_not\_dlt}), that $\oplus$ is associative (\texttt{dadd\_assoc}), unital with $0$ (\texttt{dadd\_zero\_left}, \texttt{dadd\_zero\_right}), and monotone in both arguments (\texttt{dadd\_mono}), and that \texttt{dmin} satisfies its universal property (\texttt{dmin\_le\_left}, \texttt{dmin\_le\_right}, \texttt{le\_dmin}, \texttt{dmin\_comm}).

\begin{definition}[Directed Weighted Graphs and Walks]
For $n \in \mathbb{N}$, a directed weighted edge (\texttt{Edge n}) is a triple $e = (u, v, w)$ with $u, v \in \mathrm{Fin}\,n$ and $w \in \mathbb{Z}$. A graph (\texttt{Graph n}) is a finite list of edges, and a distance function (\texttt{DistFun n}) is a map $d : \mathrm{Fin}\,n \to \mathsf{Dist}$. A directed walk $p : \mathrm{Walk}\,G\,u\,v$ is inductively constructed either as the empty walk \texttt{Walk.nil u} or by prepending an edge $e \in G$ with $e.u = u$ and $e.v = v'$ to a walk $\mathrm{Walk}\,G\,v'\,v$. Its total weight $w(p) \in \mathbb{Z}$ (\texttt{walkWeight}) and length $|p| \in \mathbb{N}$ (\texttt{walkLen}) are additive under concatenation (\texttt{walkWeight\_append}, \texttt{walkLen\_append}) and single-edge right extension \texttt{Walk.snoc} (\texttt{walkWeight\_snoc}, \texttt{walkLen\_snoc}).
\end{definition}

We also define a right-decomposition view (\texttt{SnocView}, \texttt{snocView}) splitting any walk as either empty or ending in a single edge, which simplifies the inductive step of Bellman--Ford.

\begin{definition}[Shortest-Path Specification]
Fix a graph $G$, a source $s \in \mathrm{Fin}\,n$, and a distance function $d : \mathrm{Fin}\,n \to \mathsf{Dist}$.
\begin{itemize}
\item $d$ is a \emph{walk lower bound} (\texttt{IsWalkLowerBound G s d}) if $\forall v,\, \forall p : \mathrm{Walk}\,G\,s\,v,\, d(v) \preceq w(p)$, i.e., $d(v) \le \delta(s, v)$.
\item $d$ is \emph{witnessed} (\texttt{IsWitnessed G s d}) if $\forall v,\, \forall a \in \mathbb{Z},\, d(v) = a \implies \exists p : \mathrm{Walk}\,G\,s\,v,\, w(p) = a$, i.e., $\delta(s, v) \le d(v)$ (the classical upper-bound invariant of \cite{clrs2022}).
\item $d$ gives \emph{exact shortest-path distances} (\texttt{IsShortestDist G s d}) if it is both a walk lower bound and witnessed.
\item $d$ satisfies the \emph{triangle inequality} (\texttt{SatisfiesTriangleIneq G d}) if $\forall e \in G,\, d(e.v) \preceq d(e.u) \oplus e.w$.
\end{itemize}
\end{definition}

\begin{proposition}[Uniqueness and Unreachability]
Exact shortest-path distances are pointwise unique (\texttt{shortest\_unique}). Moreover, whenever \texttt{IsShortestDist G s d} holds, a vertex $v$ satisfies $d(v) = +\infty$ if and only if no directed walk from $s$ to $v$ exists (\texttt{shortest\_eq\_none\_iff}).
\end{proposition}
\begin{proof}
For uniqueness, apply \texttt{dle\_antisymm} at each vertex $v$: if $d_2(v) = a \in \mathbb{Z}$, witnessability produces a walk $p : \mathrm{Walk}\,G\,s\,v$ of weight $a$, and the lower-bound property of $d_1$ yields $d_1(v) \preceq a = d_2(v)$; the case $d_2(v) = +\infty$ is immediate, and symmetry gives equality. For unreachability, if $d(v) = +\infty$ then any walk $p : \mathrm{Walk}\,G\,s\,v$ would force $+\infty \preceq w(p)$, a contradiction; conversely, if no walk exists then $d(v)$ cannot be finite by witnessability. Notably, \texttt{shortest\_eq\_none\_iff} depends on no Lean axioms whatsoever.
\end{proof}

\section{Relaxation Invariant and Triangle-Inequality Optimality}

Define the initial assignment $d_0$ (\texttt{initDist s}) by $d_0(s) = 0$ and $d_0(v) = +\infty$ for $v \neq s$. Clearly $d_0$ is witnessed (\texttt{initDist\_witnessed}), with the trivial empty walk witnessing $d_0(s) = 0$. Given an edge $e = (u, v, w)$, single-edge relaxation (\texttt{relaxEdge d e}) updates $d(v)$ to $\min(d(v), d(u) \oplus w)$ and leaves all other vertices unchanged. Relaxation is pointwise non-increasing (\texttt{relaxEdge\_le}) and ensures $d'(e.v) \preceq d(e.u) \oplus e.w$ (\texttt{relaxEdge\_le\_dadd}).

\begin{lemma}[Relaxation Preserves Upper-Bound Invariant]
If $d$ is witnessed with respect to $(G, s)$ and $e \in G$, then \texttt{relaxEdge d e} is also witnessed (\texttt{relax\_preserves\_upper}).
\end{lemma}
\begin{proof}
If the relaxed finite value at $v$ equals the old value $d(v)$, the old walk witness applies. Otherwise $v = e.v$ and $d'(e.v) = b + e.w$ for some finite $d(e.u) = b$. Extending the walk witness $p : \mathrm{Walk}\,G\,s\,e.u$ by $e$ via \texttt{Walk.snoc} produces a walk to $e.v$ of weight $b + e.w$.
\end{proof}

\begin{lemma}[Walk Triangle Inequality]
If $d$ satisfies the triangle inequality on all edges of $G$, then for every walk $p : \mathrm{Walk}\,G\,u\,v$, we have $d(v) \preceq d(u) \oplus w(p)$ (\texttt{walk\_triangle\_ineq}).
\end{lemma}
\begin{proof}
By induction on $p$. For the empty walk, $d(u) \preceq d(u) \oplus 0 = d(u)$. For a step $e$ followed by $r : \mathrm{Walk}\,G\,e.v\,v$, the inductive hypothesis gives $d(v) \preceq d(e.v) \oplus w(r)$, and applying monotonicity and associativity of $\oplus$ to $d(e.v) \preceq d(e.u) \oplus e.w$ yields $d(v) \preceq d(e.u) \oplus (e.w + w(r))$.
\end{proof}

\begin{theorem}[Triangle-Inequality Optimality Criterion]
Let $d : \mathrm{Fin}\,n \to \mathsf{Dist}$ satisfy $d(s) \preceq 0$, \texttt{SatisfiesTriangleIneq G d}, and \texttt{IsWitnessed G s d}. Then \texttt{IsShortestDist G s d} holds (\texttt{optimal\_of\_triangle\_ineq}).
\end{theorem}
\begin{proof}
Witnessability is assumed. For any vertex $v$ and any walk $p : \mathrm{Walk}\,G\,s\,v$, the Walk Triangle Inequality lemma (\texttt{walk\_triangle\_ineq}) gives $d(v) \preceq d(s) \oplus w(p) \preceq 0 \oplus w(p) = w(p)$.
\end{proof}

\section{Pigeonhole Principle and Cycle Shortcutting}

To prove convergence of Bellman--Ford without any external library, we explicitly construct the duplicate-free enumeration \texttt{allFins n} of $\mathrm{Fin}\,n$ (length $n$, proved in \texttt{length\_allFins}, \texttt{mem\_allFins}, and \texttt{nodup\_allFins}). By list induction using erasure (\texttt{length\_le\_of\_nodup\_subset}), any duplicate-free list contained in a second list has length at most the second list's length. Consequently, any list of length strictly greater than $n$ in $\mathrm{Fin}\,n$ contains a duplicate (\texttt{not\_nodup\_of\_length\_gt}).

Define the vertex sequence \texttt{walkVertices p} of a walk $p$, which has length $|p| + 1$ (\texttt{length\_walkVertices}). By direct induction on $p$, any vertex $x$ appearing in \texttt{walkVertices p} splits $p$ into two subwalks $p_1 : \mathrm{Walk}\,G\,u\,x$ and $p_2 : \mathrm{Walk}\,G\,x\,v$ with additive weight and length (\texttt{split\_walk\_at}). If \texttt{walkVertices p} is not duplicate-free, induction on $p$ extracts a decomposition $p = p_1 \cdot c \cdot p_2$ with a positive-length cycle $c : \mathrm{Walk}\,G\,x\,x$ (\texttt{walk\_has\_cycle\_of\_not\_nodup}).

Define a reachable negative-weight cycle (\texttt{HasReachableNegCycle G s}) by
\[
\exists u \in \mathrm{Fin}\,n,\; \exists p : \mathrm{Walk}\,G\,s\,u,\; \exists c : \mathrm{Walk}\,G\,u\,u,\; w(c) < 0.
\]

\begin{lemma}[Short-Walk Lemma]
If $\neg\,\mathrm{HasReachableNegCycle}\,G\,s$, then for every walk $p : \mathrm{Walk}\,G\,s\,v$ there exists a walk $q : \mathrm{Walk}\,G\,s\,v$ with $|q| \le n - 1$ and $w(q) \le w(p)$ (\texttt{exists\_short\_walk\_le}).
\end{lemma}
\begin{proof}
By induction on an upper bound $k \ge |p|$. If $|p| \le n - 1$, take $q = p$. Otherwise $n < |p| + 1 = |\mathrm{walkVertices}\,p|$ (note $v \in \mathrm{Fin}\,n$ guarantees $n \ge 1$), so \texttt{not\_nodup\_of\_length\_gt} and \texttt{walk\_has\_cycle\_of\_not\_nodup} extract $p_1 : \mathrm{Walk}\,G\,s\,x$, a positive-length cycle $c : \mathrm{Walk}\,G\,x\,x$, and $p_2 : \mathrm{Walk}\,G\,x\,v$ with $w(p) = w(p_1) + w(c) + w(p_2)$ and $|p| = |p_1| + |c| + |p_2|$. Since no negative cycle is reachable from $s$, we have $w(c) \ge 0$. Thus $p_1 \cdot p_2$ is strictly shorter than $p$ and has weight at most $w(p)$, and the induction hypothesis applies.
\end{proof}

\section{The Bellman--Ford Algorithm and Negative-Cycle Detection}

Define \texttt{relaxEdges d es} by sequentially applying \texttt{relaxEdge} to every edge in the list \texttt{es}, and set $\mathrm{relaxAll}\,G\,d := \mathrm{relaxEdges}\,d\,G$. Because single-edge relaxation is monotone non-increasing, after one full pass over $G$:
\begin{itemize}
\item $\mathrm{relaxAll}\,G\,d\,(v) \preceq d(v)$ for every $v$ (\texttt{relaxAll\_le});
\item $\mathrm{relaxAll}\,G\,d\,(e.v) \preceq d(e.u) \oplus e.w$ for every $e \in G$ (\texttt{relaxAll\_edge\_bound});
\item if $d$ is witnessed, then $\mathrm{relaxAll}\,G\,d$ is witnessed (\texttt{relaxAll\_preserves\_witnessed}).
\end{itemize}
Define $\mathrm{bellmanFordIter}\,G\,s\,0 := \mathrm{initDist}\,s$, $\mathrm{bellmanFordIter}\,G\,s\,(k+1) := \mathrm{relaxAll}\,G\,(\mathrm{bellmanFordIter}\,G\,s\,k)$, and $\mathrm{bellmanFord}\,G\,s := \mathrm{bellmanFordIter}\,G\,s\,(n - 1)$.

\begin{theorem}[Bellman--Ford Invariants and Correctness \cite{bellman1958,ford1956,moore1959}]
Fix any graph $G$ on $\mathrm{Fin}\,n$ and source $s \in \mathrm{Fin}\,n$.
\begin{enumerate}
\item \emph{Upper-bound invariant:} For every $k \in \mathbb{N}$, $\mathrm{bellmanFordIter}\,G\,s\,k$ is witnessed (\texttt{bellmanFordIter\_upper}); in particular, $\mathrm{bellmanFord}\,G\,s$ is witnessed (\texttt{bellmanFord\_upper}).
\item \emph{$k$-edge walk bound:} For every $k \in \mathbb{N}$ and every walk $p : \mathrm{Walk}\,G\,s\,v$ with $|p| \le k$, we have $\mathrm{bellmanFordIter}\,G\,s\,k\,(v) \preceq w(p)$ (\texttt{bellmanFord\_le\_walk\_of\_len}).
\item \emph{Exact correctness:} If $\neg\,\mathrm{HasReachableNegCycle}\,G\,s$, then \texttt{IsShortestDist G s (bellmanFord G s)} holds (\texttt{bellmanFord\_correct}), and consequently \texttt{SatisfiesTriangleIneq G (bellmanFord G s)} holds (\texttt{bellmanFord\_triangle\_of\_no\_neg\_cycle}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) follows immediately by induction on $k$ from \texttt{initDist\_witnessed} and \texttt{relaxAll\_preserves\_witnessed}. Part~(2) proceeds by induction on $k$ using \texttt{snocView}: for $k = 0$, the walk must be empty and $d_0(s) = 0$; for $k + 1$, if $p$ is empty we use monotonicity from $d_0(s) = 0$ (\texttt{bellmanFordIter\_src\_le}), and if $p = \mathrm{snoc}\,q\,e$ then $|q| \le k$, so \texttt{relaxAll\_edge\_bound} and the inductive hypothesis yield
\[
d_{k+1}(e.v) \preceq d_k(e.u) \oplus e.w \preceq w(q) + e.w = w(p).
\]
Part~(3) combines parts~(1) and~(2) with \texttt{exists\_short\_walk\_le}. The triangle inequality follows by extending the witness of any finite $d(e.u)$ along $e \in G$ and applying the walk lower bound at $e.v$.
\end{proof}

\begin{theorem}[Exact Negative-Cycle Detection]
Let $d := \mathrm{bellmanFord}\,G\,s$, and say $G$ has a \emph{relaxable edge} at $d$ (\texttt{hasRelaxableEdge G d}) if $\exists e \in G,\, d(e.u) \oplus e.w \prec d(e.v)$. Then:
\begin{enumerate}
\item The executable Boolean detector \texttt{detectNegCycle G s} returns \texttt{true} if and only if \texttt{hasRelaxableEdge G d} holds (\texttt{detectNegCycle\_eq\_true\_iff}).
\item $\mathrm{hasRelaxableEdge}\,G\,d \iff \mathrm{HasReachableNegCycle}\,G\,s$ (\texttt{bellmanFord\_detects\_neg\_cycle}).
\item Equivalently, an additional relaxation pass strictly improves some vertex distance iff a negative cycle is reachable from $s$ (\texttt{bellmanFord\_pass\_improves\_iff\_neg\_cycle}):
\[
\bigl(\exists v \in \mathrm{Fin}\,n,\; \mathrm{relaxAll}\,G\,d\,(v) \prec d(v)\bigr) \iff \mathrm{HasReachableNegCycle}\,G\,s.
\]
\end{enumerate}
\end{theorem}
\begin{proof}
For (2), if some edge violates the triangle inequality at $d$, then \texttt{bellmanFord\_triangle\_of\_no\_neg\_cycle} rules out $\neg\,\mathrm{HasReachableNegCycle}\,G\,s$. Conversely, suppose a negative cycle $c : \mathrm{Walk}\,G\,u\,u$ ($w(c) < 0$) is reachable via $p : \mathrm{Walk}\,G\,s\,u$, and assume for contradiction that no edge is relaxable. Then $d$ satisfies the triangle inequality everywhere, so \texttt{optimal\_of\_triangle\_ineq} yields \texttt{IsShortestDist G s d}. Thus $d(u) \preceq w(p)$, forcing $d(u) = a \in \mathbb{Z}$ for some $a$. Applying \texttt{walk\_triangle\_ineq} to $c$ gives $a \le a + w(c)$, contradicting $w(c) < 0$.

For (3), if no edge is relaxable at $d$, then every single-edge relaxation fixes $d$ and hence $\mathrm{relaxAll}\,G\,d = d$, so no vertex decreases. Conversely, if $e \in G$ satisfies $d(e.u) \oplus e.w \prec d(e.v)$, then $\mathrm{relaxAll}\,G\,d\,(e.v) \preceq d(e.u) \oplus e.w \prec d(e.v)$.
\end{proof}

\section{Dijkstra's Algorithm for Non-Negative Edge Weights}

Assume non-negative edge weights: $\mathrm{NonnegWeights}\,G := \forall e \in G,\, 0 \le e.w$. By induction, every walk in $G$ has non-negative weight (\texttt{walkWeight\_nonneg}).

A state (\texttt{DijkState n}) consists of a Boolean indicator $\mathrm{settled} : \mathrm{Fin}\,n \to \mathsf{Bool}$ and a tentative distance function $\mathrm{dist} : \mathrm{DistFun}\,n$. In each step (\texttt{dijkstraStep}):
\begin{enumerate}
\item \texttt{pickMinUnsettled} scans the unsettled elements of \texttt{allFins n} using \texttt{chooseBetter}. It returns \texttt{none} iff every vertex is settled (\texttt{pickMinUnsettled\_none}), and returns \texttt{some}~$u$ only when $u$ is unsettled and minimizes $\mathrm{dist}$ over all unsettled vertices (\texttt{pickMinUnsettled\_some}).
\item If \texttt{some}~$u$ is returned, $u$ is marked settled and all outgoing edges from $u$ are relaxed via \texttt{relaxFrom G st.dist u := relaxEdges st.dist (G.filter (fun e => e.u == u))}.
\end{enumerate}
Starting from all vertices unsettled and \texttt{initDist s}, running $n$ steps defines $\mathrm{dijkstra}\,G\,s := (\mathrm{dijkstraIter}\,G\,s\,n).\mathrm{dist}$.

\begin{definition}[Settled-Set Invariant]
A state $\mathrm{st}$ satisfies \texttt{DijkInv G s st} if:
\begin{enumerate}
\item \emph{witnessed:} \texttt{IsWitnessed G s st.dist};
\item \emph{settledExact:} for every settled vertex $v$ and every walk $p : \mathrm{Walk}\,G\,s\,v$, $\mathrm{st.dist}(v) \preceq w(p)$;
\item \emph{settledEdge:} for every edge $e \in G$ with $e.u$ settled, $\mathrm{st.dist}(e.v) \preceq \mathrm{st.dist}(e.u) \oplus e.w$;
\item \emph{srcLe:} $\mathrm{st.dist}(s) \preceq 0$.
\end{enumerate}
\end{definition}

Note that properties~(3) and~(4) immediately imply that every vertex (in particular every unsettled vertex) has tentative distance at most the weight of every walk whose vertices strictly prior to the endpoint are all settled (\texttt{dijkInv\_via\_settled\_le}).

\begin{lemma}[Exit-Edge Cut Bound and Greedy Exactness]
Assume \texttt{NonnegWeights G} and \texttt{DijkInv G s st}. If $u$ is an unsettled vertex minimizing $\mathrm{st.dist}$ among all unsettled vertices, then for every walk $p : \mathrm{Walk}\,G\,s\,u$, we have $\mathrm{st.dist}(u) \preceq w(p)$ (\texttt{min\_unsettled\_exact}).
\end{lemma}
\begin{proof}
If $s$ is unsettled, minimality of $u$, \texttt{srcLe}, and \texttt{walkWeight\_nonneg} give $\mathrm{st.dist}(u) \preceq \mathrm{st.dist}(s) \preceq 0 \preceq w(p)$. Otherwise $s$ is settled, and we apply a general cut lemma (\texttt{exit\_walk\_bound}): for any walk $q : \mathrm{Walk}\,G\,a\,v$ from a settled vertex $a$ to an unsettled vertex $v$, we prove $\mathrm{st.dist}(u) \preceq \mathrm{st.dist}(a) \oplus w(q)$ by induction on $q$. The empty case is impossible. For a leading edge $e : a \to y$ followed by $r : \mathrm{Walk}\,G\,y\,v$: if $y$ is settled, apply the inductive hypothesis to $r$ and \texttt{settledEdge} to $e$; if $y$ is unsettled, minimality gives $\mathrm{st.dist}(u) \preceq \mathrm{st.dist}(y)$, \texttt{settledEdge} gives $\mathrm{st.dist}(y) \preceq \mathrm{st.dist}(a) \oplus e.w$, and non-negativity of $w(r)$ gives $\mathrm{st.dist}(a) \oplus e.w \preceq \mathrm{st.dist}(a) \oplus (e.w + w(r))$.
\end{proof}

\begin{theorem}[Invariant Preservation, Termination, and Correctness \cite{dijkstra1959}]
Assume \texttt{NonnegWeights G}. Then:
\begin{enumerate}
\item \texttt{DijkInv G s (dijkstraIter G s k)} holds for every $k \in \mathbb{N}$ (\texttt{dijkstra\_settled\_invariant}).
\item After $n$ iterations, every vertex is settled (\texttt{dijkstra\_all\_settled}).
\item $\mathrm{dijkstra}\,G\,s$ computes exact shortest-path distances: \texttt{IsShortestDist G s (dijkstra G s)} (\texttt{dijkstra\_correct}).
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), the base case is immediate. In a step selecting an unsettled minimum $u$, \texttt{min\_unsettled\_exact} proves that $u$ already achieves a lower bound on all walks from $s$. By \texttt{relaxFrom\_eq\_of\_lower\_bound}, relaxing any list of edges from $G$ leaves a witnessed distance unchanged whenever it is already a lower bound on all walks from $s$. Therefore \texttt{relaxFrom G st.dist u} leaves $\mathrm{st.dist}(v)$ unchanged both for $v = u$ and for every previously settled vertex $v$. This preserves \texttt{settledExact} (now including $u$), preserves \texttt{settledEdge} for old settled vertices (by monotonicity) and establishes it for $u$ (by \texttt{relaxFrom\_edge\_bound}), and preserves \texttt{witnessed} and \texttt{srcLe}.

For (2), track $\mathrm{settledCount}(S) := |\{v \in \mathrm{allFins}\,n : S(v) = \mathrm{true}\}|$. Each step either finds no unsettled vertices (so all vertices are already settled) or marks an unsettled vertex settled, incrementing \texttt{settledCount} by~$1$ (\texttt{settledCount\_insert\_eq}). Induction yields that after $k$ steps either all vertices are settled or $k \le \mathrm{settledCount}$. Since $\mathrm{settledCount} \le n$ (\texttt{settledCount\_le\_n}), at $k = n$ all vertices must be settled (\texttt{all\_settled\_of\_count\_eq}).

Part~(3) follows immediately by combining (1) and (2).
\end{proof}

\section{Verification and Axiom Audit}

All definitions and theorems in \texttt{ShortestPaths.lean} (1{,}284 lines, 52{,}133 bytes) were checked by Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, and zero custom axioms. Table~\ref{tab:axioms} reproduces the complete 24-declaration \texttt{\#print axioms} audit archived verbatim in \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\scriptsize
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Order transitivity & \texttt{dle\_trans} & \texttt{propext, Classical.choice, Quot.sound} \\
Order antisymmetry & \texttt{dle\_antisymm} & \texttt{propext, Classical.choice, Quot.sound} \\
Order totality & \texttt{dle\_total} & \texttt{propext, Classical.choice, Quot.sound} \\
Addition associativity & \texttt{dadd\_assoc} & \texttt{propext, Classical.choice, Quot.sound} \\
Shortest-distance uniqueness & \texttt{shortest\_unique} & \texttt{propext, Classical.choice, Quot.sound} \\
Infinity iff unreachable & \texttt{shortest\_eq\_none\_iff} & \emph{none} \\
Relaxation upper bound & \texttt{relax\_preserves\_upper} & \texttt{propext, Classical.choice, Quot.sound} \\
Walk triangle inequality & \texttt{walk\_triangle\_ineq} & \texttt{propext, Classical.choice, Quot.sound} \\
Triangle-ineq. optimality & \texttt{optimal\_of\_triangle\_ineq} & \texttt{propext, Classical.choice, Quot.sound} \\
Pigeonhole duplicate lemma & \texttt{not\_nodup\_of\_length\_gt} & \texttt{propext, Classical.choice, Quot.sound} \\
Short-walk lemma & \texttt{exists\_short\_walk\_le} & \texttt{propext, Classical.choice, Quot.sound} \\
Bellman--Ford upper bound & \texttt{bellmanFord\_upper} & \texttt{propext, Classical.choice, Quot.sound} \\
$k$-edge walk bound & \texttt{bellmanFord\_le\_walk\_of\_len} & \texttt{propext, Classical.choice, Quot.sound} \\
Bellman--Ford correctness & \texttt{bellmanFord\_correct} & \texttt{propext, Classical.choice, Quot.sound} \\
Bellman--Ford triangle ineq. & \texttt{bellmanFord\_triangle\_of\_no\_neg\_cycle} & \texttt{propext, Classical.choice, Quot.sound} \\
Boolean detector spec & \texttt{detectNegCycle\_eq\_true\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Neg.-cycle detection (edge) & \texttt{bellmanFord\_detects\_neg\_cycle} & \texttt{propext, Classical.choice, Quot.sound} \\
Neg.-cycle detection (pass) & \texttt{bellmanFord\_pass\_improves\_iff\_neg\_cycle} & \texttt{propext, Classical.choice, Quot.sound} \\
Minimum-unsettled spec & \texttt{pickMinUnsettled\_some} & \texttt{propext, Classical.choice, Quot.sound} \\
All-settled termination test & \texttt{pickMinUnsettled\_none} & \texttt{propext, Classical.choice, Quot.sound} \\
Via-settled walk bound & \texttt{dijkInv\_via\_settled\_le} & \texttt{propext, Classical.choice, Quot.sound} \\
Dijkstra settled invariant & \texttt{dijkstra\_settled\_invariant} & \texttt{propext, Classical.choice, Quot.sound} \\
Dijkstra terminates in $n$ & \texttt{dijkstra\_all\_settled} & \texttt{propext, Classical.choice, Quot.sound} \\
Dijkstra correctness & \texttt{dijkstra\_correct} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete 24-declaration Lean~4.37.1 kernel axiom audit of \texttt{ShortestPaths.lean} (namespace \texttt{ShortestPaths}; verbatim log in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}